\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,top=25mm,bottom=28mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,array,tabularx}
\DisableLigatures{family=lmtt}
\usepackage{tikz,float}
\usepackage{xcolor}
\definecolor{ink}{RGB}{26,57,92}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={A 13/12 Lower Bound for Pancake Sorting},pdfauthor={Daniil Shapko},
  pdfkeywords={pancake number, prefix reversals, permutations, graph diameter}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\id}{I}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\F}{F_{m,q,a}}
\newcommand{\code}[1]{\textnormal{\texttt{\detokenize{#1}}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\entry}[3]{#1 & \texttt{#2} & \texttt{#3}\\}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\title{\bfseries A \texorpdfstring{\boldmath$13/12$}{13/12} Lower Bound for Pancake Sorting}
\author{Daniil Shapko\\[3pt]
  \small MIREA -- Russian Technological University, Moscow, Russia}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Let \(P(n)\) be the diameter of the pancake graph on permutations
of length \(n\). We prove that
\(P(n)\ge n+\lfloor(n+17)/12\rfloor+\ind{n=30}\) for every \(n\ge11\).
In particular, \(\liminf_{n\to\infty}P(n)/n\ge13/12\).
We exhibit a permutation of length twelve whose \(q\)-fold direct sum
requires exactly \(13q\) prefix reversals to sort. The proof counts
both endpoints of every contact formed and later broken during sorting.
A finite calculation and a path contraction show that removing a copy
with fewer than two such endpoints saves at least thirteen flips.
For a second block, a history bit lets us delete all visits at once. The Lean~4 formalization proves the bounds and exact
distances, including the case \(n=30\), using compiled evaluation
for the finite checks.
\end{abstract}


\section{Introduction}\label{sec:intro}

We represent a stack by a permutation \(w=w_1\cdots w_n\), with the
top on the left. A \emph{flip} of length \(k\), \(2\le k\le n\),
reverses the first \(k\) letters. Let \(\id_n=1\,2\cdots n\), write
\(d(w)\) for the minimum number of flips taking \(w\) to \(\id_n\),
and set \(P(n)=\max_{w\in S_n}d(w)\). We consider unsigned permutations.
Every stack can be sorted by bringing the largest remaining pancake
to the top and then moving it to its final position, omitting
unnecessary flips. Since relabelling commutes with flips and can
send any target to \(\id_n\), \(P(n)\) is also the diameter of the
pancake graph.

Gates and Papadimitriou~\cite{GP} obtained the lower bound \(17n/16\)
for multiples of \(16\). Heydari and Sudborough~\cite{HS} raised it to
\(15n/14\) for multiples of \(14\). Using guarded blocks, Peczarski~\cite{P}
proved \(P(n)\ge\lfloor(15n+9)/14\rfloor\) for all \(n\ge6\).
In the other direction, Chitturi et al.~\cite{Ch} proved
\(P(n)\le18n/11+O(1)\).

\begin{theorem}[Pancake number]\label{th:main}
For every integer \(n\ge11\),
\begin{equation}\label{eq:main}
 P(n)\ \ge\ n+\left\lfloor\frac{n+17}{12}\right\rfloor+\ind{n=30}.
\end{equation}
For each such \(n\) an explicit permutation has distance equal to the
right-hand side. In particular,
\(\displaystyle\liminf_{n\to\infty} P(n)/n\ge13/12\).
\end{theorem}

Here \(\ind{n=30}\) equals one at \(30\) and zero elsewhere.
The gain over \(15/14\) is \(1/84\) in the lower bound for the
limit inferior of \(P(n)/n\). Rokicki~\cite{Rok} already lists witnesses for \(P(n)\ge n+4\)
at \(26\le n\le30\). At \(30\) we give a different witness and
two checks of its distance. Our formula need not give the strongest
known bound at each finite size.

A flip can cross several block boundaries, so additivity of
distances requires proof. We count both endpoints of each contact formed and later
broken along a sorting path. Each repeated block either receives at
least two endpoints or can be deleted at a saving of at least thirteen
flips. The induction allows flips that separate adjacent consecutive values.

Sections~\ref{sec:ports}--\ref{sec:deletion} establish the dichotomy
for the blocks below. Sections~\ref{sec:exact}--\ref{sec:finite} prove
both theorems. Section~\ref{sec:lean} describes the formalization.

\section{The construction and its sorting paths}\label{sec:construction}

For a word \(w\) let \(w+p\) denote the result of adding \(p\) to every
letter. Write \(uv\) for concatenation and \(u\oplus w=u(w+|u|)\).
The exponent \(C^{\oplus q}\) denotes a direct sum of \(q\) copies,
with \(C^{\oplus0}=\id_0\) the empty word. Put
\begin{equation}\label{eq:CV}
\begin{aligned}
 C&=(1,9,3,6,12,4,7,10,2,8,11,5),\\
 V&=(1,5,7,3,6,4,2,8,10,12,9,11).
\end{aligned}
\end{equation}
For \(m\in\{7,\ldots,18\}\), let \(R_m\) be the length-\(m\) word in
Table~\ref{tab:roots}. For \(q\in\mathbb Z_{\ge0}\) and \(a\in\{0,1\}\) define
\begin{equation}\label{eq:family}
 \F=R_m\oplus C^{\oplus q}\oplus V^{\oplus a},
 \qquad N=m+12q+12a .
\end{equation}
The shifts in a direct sum place the blocks on disjoint consecutive
label intervals, so both constructions give permutations. We call the
first block the \emph{root}. In a nonempty pure power the root is the
first copy of \(C\). The \emph{tail} is the last block of a word
with at least two blocks.

In Peczarski's notation~\cite{P}, suppressing the right guard,
\(R_7=\tau_{7ge}\) and \(V=R_7\oplus\tau_{5a}\). We treat \(V\) as
one block. The local tests below concern temporary contacts on
the two sides of each pancake and require no guardedness hypothesis.

\begin{theorem}[Exact distances]\label{th:exact}
Throughout the parameter ranges above,
\begin{align}
 d(C^{\oplus q})&=13q,\label{eq:pure}\\
 d(\F)&=m+1+13q+14a=N+1+q+2a .\label{eq:exact}
\end{align}
\end{theorem}

\begin{lemma}[Lifting a sorting sequence]\label{lem:upper}
The right-hand sides of~\eqref{eq:pure} and~\eqref{eq:exact} are
upper bounds for the respective distances.
\end{lemma}
\begin{proof}
Reading the flip lengths in Table~\ref{tab:roots} from left to right
sorts each \(R_m\) in \(m+1\) flips and leaves any appended suffix
unchanged.

For the next block \(W\in\{C,V\}\), treat the sorted prefix as a
single symbol \(X\). A flip reverses the order of the symbols in
its prefix and reverses the orientation of \(X\) whenever the prefix
contains it. Ordinary letters have length one and carry no orientation.
In the two sequences below, lengths count \emph{symbols}.
\begin{equation}\label{eq:macros}
\begin{array}{c@{\qquad}l@{\qquad}c}
 \text{input}&\text{prefix lengths}&\text{output}\\[2pt]
 XC& 5,12,3,10,6,11,9,13,3,6,10,3,12 & X\id_{12}\\
 XV& 3,5,6,9,4,2,7,4,11,13,12,11,10,7 & X\id_{12}
\end{array}
\end{equation}
In both outputs \(X\) is in its initial orientation. For example, the
first flip for \(C\) takes \(X\,1\,9\,3\,6\) to
\(6\,3\,9\,1\,\rev(X)\). If \(X\) represents \(p\) letters, the
physical length of this flip is \(p+4\).

In general, expand each occurrence of \(X\) into the chosen word
or its reverse, and shift the ordinary letters by the required offset.
For a split of a symbolic word into \(U\) and \(T\), the expansion
of the flipped word is the reverse of the expansion of \(U\), followed
by the expansion of \(T\). This follows from
\(\rev(uv)=\rev(v)\rev(u)\). Each symbolic flip therefore lifts to
one reversal of the expanded prefix. Omit reversals of length zero or one.
This convention also covers the empty prefix before the first copy
in a pure power. Applying~\eqref{eq:macros} from left to right leaves
the unsorted suffix fixed at each stage. The two rows use at most
\(13\) and \(14\) flips per copy, respectively. Summing over the
copies and adding the initial root sequence in the second family
gives the two upper bounds.
\end{proof}

\newpage
\section{Contacts and their endpoints}\label{sec:ports}

\subsection{Ports and contacts}

Consider an arbitrary sorting path of length \(L\) for a nonempty
word of size \(N\) in Theorem~\ref{th:exact}. Append a fixed plate
\(N+1\). Give pancake \(i\) two \emph{ports}, its initially upper
side \(+i\) and its initially lower side \(-i\). The plate has just
one port, \(+(N+1)\). A signed letter \(u\) has upper port \(u\)
and lower port \(-u\). Start all letters positive. Reverse and negate
the selected prefix at every step. Forgetting the signs gives back
the given path, and the final signs are unrestricted.

A \emph{contact} is the unordered pair of touching ports of consecutive
letters, including the contact with the plate. The upper port of the
first letter is the unique free port. Let \(t\) be the first signed
letter, \(x\) the last signed letter in the flipped prefix, and \(y\)
the first signed letter after it, possibly the plate. The move is
\begin{equation}\label{eq:cut}
 \underbrace{\{ -x,y\}}_{\text{removed}}
 \quad\longmapsto\quad
 \underbrace{\{t,y\}}_{\text{inserted}},
 \qquad
 \underbrace{t}_{\text{old free port}}
 \quad\longmapsto\quad
 \underbrace{-x}_{\text{new free port}} .
\end{equation}
Indeed, an adjacent pair \(u,v\) strictly within the flipped part
becomes \(-v,-u\) and keeps the contact \(\{-u,v\}\). A real flip
has length at least two, so the top and the last flipped pancake
are distinct.

\subsection{Temporary contacts and block charges}

An inserted contact is \emph{permanent} if it survives to the end and
\emph{temporary} if it is later removed. Cutting a pair and reinserting
it starts a new occurrence. In particular, a contact between consecutive
values can be temporary.

In local labels each block \(W\) starts with \(1\), and the word
\(W\,(|W|+1)\) has no consecutive values in adjacent positions.
These two properties follow by inspection of~\eqref{eq:CV} and
Table~\ref{tab:roots}. Thus no initial contact joins consecutive
values, even at a block boundary or at the plate. Every final contact
joins consecutive values, so the path cuts every initial contact. The \(N\) final contacts thus
account for exactly \(N\) permanent insertions among the \(L\) flips.

Suppose a block of size \(s\) uses the interval of labels
\([A,B-1]\), where \(B=A+s\). Its \emph{extended block} also contains
\(B\), the first pancake of the next block or the plate. Assign to
the block the fixed port set
\begin{equation}\label{eq:owner}
 S=\{-A,+B\}\ \cup\ \{\pm i:A<i<B\}
 \ \cup\
 \begin{cases}
  \{+A\},&\text{for the root},\\
  \varnothing,&\text{otherwise}.
 \end{cases}
\end{equation}
At each shared boundary, the positive port belongs to the preceding
block and the negative port to the following block. The root receives
the initial free port, and the last block receives the plate port.
These sets partition all \(2N+1\) ports.

\begin{lemma}[Balance]\label{lem:balance}
Let \(h_S\) count the endpoints in \(S\) of all temporary insertions,
with multiplicity. Then
\begin{equation}\label{eq:balance}
 \sum_S h_S=2(L-N).
\end{equation}
\end{lemma}
\begin{proof}
Each of the \(L-N\) temporary occurrences contributes once for each
of its two ports. Both contributions can go to the same block.
\end{proof}

This endpoint count is the \emph{charge} of the block. Our local
bound is independent of \(L\) and of the number of other blocks.
A contact is \emph{crossing} if it has exactly one endpoint in \(S\).
A state is \emph{external} for \(S\) if its free port lies outside
\(S\). Both definitions distinguish the two physical sides of a
boundary pancake.

\section{A finite calculation for one block}\label{sec:local}

The local calculation retains the signs of the letters in the
extended block and represents each nonempty run of outside letters
by a single symbol. Its state space depends only on the block,
its position in the construction and the budget.

\subsection{Local words, prices and a history bit}\label{sec:rules}

Use local labels \(1,\ldots,b\), where \(b=s+1\), by subtracting
\(A-1\) from absolute values in \([A,B]\) and retaining their signs.
Replace each maximal nonempty run of other letters by one zero.
Include the plate in this encoding. The three roles have the following
start and target patterns, with \(W\) in its local labels. Only the
absolute values in the target column are prescribed.
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
 \text{role}&\text{start}&\text{target pattern}\\ \hline
 \text{root}& W\, b\,0&\id_b\,0\\
 \text{middle}&0\,W\, b\,0&0\,\id_b\,0\\
 \text{tail}&0\,W\, b&0\,\id_b
\end{array}
\]
In the root row append a fixed zero below the plate before compression.
If there is another block, the plate already has code zero and the
two zeros merge. Otherwise the plate is \(+b\) and the extra contact
has weight zero because neither \(-b\) nor \(0\) is owned.
In the tail row \(b\) is the plate and stays last and positive.
The local rules may allow cuts that have no physical realization,
for example inside a one-letter outside run. Only the projection
from real paths to local paths is needed.

Let \(p(z)\) be the indicator that the port with local code \(z\)
belongs to \(S\). On the codes that occur it is given by
\[
 p(z)=
 \begin{cases}
 0,&z=0\text{ or }z=-b,\\
 0,&z=+1\text{ and the block is not the root},\\
 1,&\text{otherwise}.
 \end{cases}
\]
For \(u,v\) adjacent in a local word the weight of their contact
is \(p(-u)+p(v)\). Define \(G(u,v)\in\{0,1\}\) to test whether the
contact can contribute to the final configuration. For two nonzero
letters the test is \(\bigl||u|-|v|\bigr|=1\). With one zero the
test succeeds if the other absolute value is \(1\) in a nonroot row,
or \(b\) in a nontail row. Set \(G(0,0)=0\). The test ignores signs.
It allows every final contact of positive weight. Indeed, the only
values outside \([A,B]\) consecutive to a local value are \(A-1\)
and \(B+1\), when present.

A state is a triple \((u,d,e)\) consisting of the compressed signed
word, the exact price spent so far and a bit. Initially \(d=e=0\).
For \(V\) the bit remembers whether an external state with a crossing
contact has ever occurred. In a word \(v\) this event is detected by
\begin{equation}\label{eq:exposure}
 p(v_1)=0
 \quad\text{and}\quad
 p(-v_i)\ne p(v_{i+1})\ \text{for some }1\le i<|v|.
\end{equation}
For all other tests the bit stays zero.

Double each zero in \(u\) to obtain \(z\). This distinguishes a cut within
a run from a cut at its boundary. For each \(2\le k<|z|\)
set \(t=z_1,\ x=z_k,\ y=z_{k+1}\) and compute
\begin{equation}\label{eq:price}
 c=G(x,y)\bigl(p(-x)+p(y)\bigr)
   +\bigl(1-G(t,y)\bigr)\bigl(p(t)+p(y)\bigr).
\end{equation}
Discard the move if \(d+c>H\), where \(H\) is the test budget.
Otherwise reverse and negate the first \(k\) letters of \(z\), with
\(-0=0\), and merge adjacent zeros to obtain \(v\). The successor is
\((v,d+c,e')\). In the \(V\) test \(e'\) is the logical disjunction
of \(e\) and~\eqref{eq:exposure} for \(v\). Once set, the bit stays set.

\subsection{Projection of a sorting path}\label{sec:project}

\begin{lemma}[Projection and price]\label{lem:projection}
Fix a block of charge \(h_S\) in a real sorting path. If \(h_S\le H\),
the local rules reach a target with price exactly \(h_S\) and the actual
final signs of the local letters. For \(V\) the final bit records
exactly whether any external state of the path had a crossing contact.
\end{lemma}
\begin{proof}
\emph{Projection of a flip.}
Consider a flip before imposing the budget. A run of outside letters
wholly on one side of the cut contributes two zeros on that side.
A run split into two nonempty parts contributes one zero on each side.
These placements determine the corresponding cut in the doubled word.
The nonzero letters retain their order and signs until the reversal.
Reversing the prefix and merging zeros now gives exactly the
compressed successor. In particular a cut at the end of an outside
run can still change its contact with the next local letter.

The suffix contains the plate, so the projected suffix is nonempty.
A projected prefix of length one cannot consist of a single local
letter, since a flip reverses at least two letters. The only other
possibility is a cut between the two leading zeros. The flip then
lies strictly inside the leading outside run of the current word. It preserves the local
word and costs zero since \(t=x=y=0\), so we omit it.

Contacts within an outside run have both ports outside \(S\), so
compression preserves all crossings. The first symbol determines
whether the free port is external. The initial state of \(V\) has no
crossing, and an omitted step preserves the condition
in~\eqref{eq:exposure}. Hence the bit records precisely the stated event.

\emph{Computing the price.}
For a compressed word \(u\) introduce the potential
\begin{equation}\label{eq:potential}
 Q(u)=\sum_{i=1}^{|u|-1}
 G(u_i,u_{i+1})\bigl(p(-u_i)+p(u_{i+1})\bigr).
\end{equation}
Doubling or merging a zero changes only zero-weight contacts.
An internal reversal changes \(u_i,u_{i+1}\) into
\(-u_{i+1},-u_i\), preserving its summand. In~\eqref{eq:cut}
the new adjacent letters are \(-t,y\), so the new weight is
\(w_{\rm ins}=p(t)+p(y)\), and \(G(-t,y)=G(t,y)\).
Consequently
\begin{align*}
 Q(v)-Q(u)
 &=G(t,y)w_{\rm ins}-G(x,y)\bigl(p(-x)+p(y)\bigr),\\
 c&=w_{\rm ins}+Q(u)-Q(v).
\end{align*}
Initially \(Q=0\). Contacts within the extended block fail \(G\).
Outside runs meet it only at unowned ports (\(+1\) on the left for a
nonroot block, \(-b\) on the right).
At the target all contacts of positive weight pass \(G\). Thus the
final potential is the total weight of permanent insertions. Summing
the second identity cancels those weights and gives \(d=h_S\).
This equality holds for the complete path, since a temporary insertion
that passes \(G\) contributes to the price only when cut.

All prices in~\eqref{eq:price} are nonnegative, so every partial
sum is at most \(h_S\le H\). The projection reaches the target pattern
with the actual signs because the real path ends at \(\id_N\).
\end{proof}

\subsection{Finite enumeration and certificates}\label{sec:checks}

\begin{lemma}[Local tests]\label{lem:tests}
The following statements hold for the sorting paths of
Theorem~\ref{th:exact}.
\begin{enumerate}
\item Every root \(R_m\), and also \(C\) as root, has charge at least two.
\item A nonfirst \(C\) of charge at most one has charge one and both
boundary letters \(A,B\) positive at the end.
\item A tail \(V\) of charge at most two has charge two and both
boundaries positive at the end. At every external state for this
block there is no crossing contact.
\end{enumerate}
\end{lemma}
\begin{proof}
Use \(H=1\) for the roots and for nonfirst copies of \(C\), and
\(H=2\) for \(V\). For a root, every target is forbidden. For a
nonfirst \(C\), a target is admissible precisely when \(d=1\) and
neither \(-1\) nor \(-b\) occurs. For \(V\), admissibility requires
\(d=2\), the same two positive signs and \(e=0\). We test every
occurrence of the target pattern, including states with successors.

There are \(b\) signed letters with distinct nonzero absolute
values, at most \(b+1\) zeros, \(H+1\) prices and at most two bit
values. Each state enters the queue at most once, so the algorithm
that produces Table~\ref{tab:local} terminates.
\begin{quote}\small
\begin{tabbing}
\quad\=\quad\=\quad\=\quad\=\kill
Set \(T=\{(\text{start},0,0)\}\) and enqueue this state.\\
While the queue is nonempty, remove a state \(s=(u,d,e)\).\\
\>Reject if \(s\) is a forbidden target.\\
\>Double the zeros of \(u\) to form \(z\).\\
\>For \(k=2,\ldots,|z|-1\), compute \(c\) by~\eqref{eq:price}.\\
\>\>If \(d+c\le H\), form \(s'=(v,d+c,e')\) by the rules above.\\
\>\>\>If \(s'\notin T\), insert it into \(T\) and enqueue it.\\
Return \(T\) when the queue is empty.
\end{tabbing}
\end{quote}

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Block and role & \(H\) & States & Cuts & Within budget & Targets & Bit set\\
\midrule
Roots \(R_7,\ldots,R_{18}\) & 1 & 4\,255 & 66\,799 & 5\,665 & 0 & 0\\
\(C\), root & 1 & 316 & 4\,420 & 478 & 0 & 0\\
\(C\), middle & 1 & 10\,356 & 155\,380 & 17\,778 & 4 & 0\\
\(C\), tail & 1 & 481 & 6\,305 & 587 & 2 & 0\\
\(V\), tail & 2 & 10\,358 & 141\,924 & 14\,308 & 20 & 7\,361\\
\midrule
Total &  & 25\,766 & 374\,828 & 38\,816 & 26 & 7\,361\\
\bottomrule
\end{tabular}
\caption{Enumeration with exact prices. Cuts count all lengths in each
doubled word before the budget test, including repeated successors.
The last column counts states with \(e=1\). None of the \(26\) target
states is forbidden.}\label{tab:local}
\end{table}

For each of the sixteen instances the Lean checker certifies that
\(T\) contains the initial state, excludes every forbidden target
and is closed under all moves within budget. Induction on the number
of steps puts every reachable state in any set with these properties.
The counts in Table~\ref{tab:local} are reproducibility checks.
The checker compares full states on a key match. The argument
therefore allows key collisions and uses only the three certified
properties of the set. Lemma~\ref{lem:projection} gives the three
assertions, the last by the interpretation of the history bit.
\end{proof}

\paragraph{A block of charge one.}
Sort \(R_7\oplus C\) as in Lemma~\ref{lem:upper}. The first eight
flips have zero price for \(C\) and leave its local word equal to
\(0\,C\,13\). The first symbolic flip of the \(C\) row in
\eqref{eq:macros} has physical length \(11\), or length \(6\) in
the doubled local word. Here \((t,x,y)=(0,6,12)\). Both tests
\(G(6,12)\) and \(G(0,12)\) fail, so the price
is \(p(0)+p(12)=1\). The new contact is \(\{+1,+19\}\) in global ports. Its local
codes are \(0,+12\).
The next eleven flips leave that contact intact and the last flip
removes it. All twelve of these later flips cost zero by~\eqref{eq:price}.
The block therefore has charge one.

\section{Deleting a block from a sorting path}\label{sec:deletion}

Consider a nonfirst block of size \(s\) with both boundary letters
positive at the end. At the start and at the end all \(2s\) ports
of \(S\) are paired within \(S\). Indeed, at either endpoint the
stack runs from \(A\) through precisely the strictly interior labels
to \(B\), using \(-A\) and \(+B\) at its two ends. The free port is
outside \(S\) at both times. Thus every crossing occurrence is temporary.

\newpage
\begin{lemma}[Deleting visits]\label{lem:delete}
Let \([A,B)\) be a nonfirst block of size \(s\) as above, with \(A,B\)
positive at the end. Assume that no initial contact touching \(S\)
survives, no external state has a crossing contact and no temporary
insertion has both endpoints in \(S\). Erasing the labels
\(A,\ldots,B-1\) and standardizing gives a sorting path of length
\(\ell\) with \(\ell+s+h_S\le L\).
\end{lemma}
\begin{proof}
List all external times, including \(0,L\). Each successive pair bounds
one step or a \emph{visit} of at least two steps with the free port in
\(S\) at every intermediate state.

\emph{Contacts during a visit.}
In~\eqref{eq:cut}, write \(f=t\), \(g=-x\) for the old and new free
ports. The step replaces \(\{g,y\}\) by \(\{f,y\}\). Here \(\mathrm{in}\)
means membership in \(S\).
\[
\begin{array}{lccc}
 \text{step}&f&g&y\\ \hline
 \text{single step between external states}&\mathrm{out}&\mathrm{out}&\mathrm{out}\\
 \text{entry into a visit}&\mathrm{out}&\mathrm{in}&\mathrm{in}\\
 \text{strictly inside a visit}&\mathrm{in}&\mathrm{in}&\text{either}\\
 \text{exit from a visit}&\mathrm{in}&\mathrm{out}&\mathrm{in}
\end{array}
\]
In the first two rows the removed contact cannot cross, since the
starting state is external. In the last row the inserted contact
cannot cross, since the resulting state is external. Thus every
contact changed in a visit touches \(S\). The contacts wholly outside
\(S\) agree at the two ends of the visit. They pair all outside ports
except one, so the same port is free at both ends.

\emph{The word after erasure.}
Join the two physical ports of each pancake by an edge. Together
with the contacts these edges form one path from the free port to
the plate. At an external state without crossing contacts, take the
subgraph on \(S\) with its contacts and the edges through the pancakes
strictly between \(A\) and \(B\) in value. Only \(-A\) and \(+B\)
have degree one. Every other vertex has degree two. A cycle is
impossible in a subgraph of a path. Thus this subgraph is a single
path from \(-A\) to \(+B\), possibly traversed in reverse.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\tikzset{port/.style={circle,draw=black,fill=white,inner sep=1.65pt,line width=.55pt},
owned/.style={port,draw=ink,fill=ink},
bar/.style={line width=1.3pt},link/.style={line width=.65pt},
walk/.style={line width=1.1pt,draw=ink,dash pattern=on 3.2pt off 1.8pt}}
\draw[link] (0,0)--(1.05,0);
\draw[bar] (1.05,0)--(2.4,0);
\draw[walk] (2.4,0)--(7.5,0);
\draw[bar] (7.5,0)--(8.85,0);
\draw[link] (8.85,0)--(9.9,0);
\foreach \x/\name in {1.05/{+A},2.4/{-A},7.5/{+B},8.85/{-B}}{
\node[above] at (\x,.07) {$\name$};}
\node[port] at (1.05,0) {};
\node[owned] at (2.4,0) {};
\node[owned] at (7.5,0) {};
\node[port] at (8.85,0) {};
\node[ink,above] at (4.95,.07) {path on \(S\)};
\node[below] at (1.725,-.04) {\(A\)};
\node[below] at (8.175,-.04) {\(B\)};
\draw[link] (0,-1.28)--(4.275,-1.28);
\draw[bar] (4.275,-1.28)--(5.625,-1.28);
\draw[link] (5.625,-1.28)--(9.9,-1.28);
\node[owned] at (4.275,-1.28) {};
\node[port] at (5.625,-1.28) {};
\node[above] at (4.275,-1.2) {\(+B\)};
\node[above] at (5.625,-1.2) {\(-B\)};
\node[below] at (4.95,-1.32) {\(B\)};
\node[anchor=east] at (-.2,0) {before};
\node[anchor=east] at (-.2,-1.28) {after};
\end{tikzpicture}
\caption{Erasing \(A,\ldots,B-1\) at a visit endpoint. The outside
connection at \(+A\) is transferred to \(+B\). The display can be
read in either direction. If \(+A\) is free, \(+B\) becomes free.
If \(B\) is the plate, the path ends at \(+B\).}\label{fig:erase}
\end{figure}

Contract the edge through \(A\) and the path on \(S\) to the vertex
\(+B\) as in Figure~\ref{fig:erase}. In either direction of traversal,
this erases precisely the labels in \([A,B)\). The surviving contacts
are the outside contacts with \(+A\) replaced by \(+B\), hence are
identical at the two endpoints. They determine the signed word.
Starting at the plate, follow the unique contact to the lower port
of the next pancake, cross to its opposite port and repeat up to
the free end. Each label occurs once. If \(B=N+1\), the vertex
\(+B\) itself is the plate.

\emph{Number of flips saved.}
Discard all visits. Across each discarded visit the erased words agree.
Each remaining flip reverses the surviving part of its prefix because
erasure commutes with reversal. Omit lengths zero and one and subtract
\(s\) from each surviving label at least \(B\).

By the table, a step belongs to a visit exactly when its insertion
touches \(S\). Of these insertions, \(s\) are permanent since the \(2s\)
ports end in \(s\) pairs and every initial contact touching \(S\) was cut.
Each temporary one crosses and contributes one endpoint. Thus the
visits account for \(s+h_S\) steps.
\end{proof}

\newpage
\begin{corollary}[The two savings]\label{cor:savings}
A nonfirst \(C\) with \(h_S\le1\) can be deleted at a saving of at
least \(13\) flips. A tail \(V\) with \(h_S\le2\) can be deleted at
a saving of at least \(14\) flips.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:tests} gives positive boundaries and charges \(1\)
and \(2\), respectively. Every initial contact within \(S\) is cut.
After the first such cut the free port is in \(S\), so an entry occurs.
At the first entry, exactly one of the removed and inserted contacts
crosses the boundary, since \(f\) and \(g\) lie on opposite sides
of \(S\). Since there are no initial crossings, the path inserts
a crossing at or before this step. This crossing is temporary.
A temporary insertion with both endpoints in \(S\) would then raise
the charge to at least three.

For \(V\), Lemma~\ref{lem:tests} excludes crossings at every external
state. For \(C\) there is at most one crossing occurrence in the entire
path. At an external state all \(2s\) ports in \(S\) are paired, so
the number of crossings is even and hence zero.
Lemma~\ref{lem:delete} applies in both cases with \(s=12\).
\end{proof}

For \(V\), parity alone permits two simultaneous crossings at an
external state when the charge is two. The history bit excludes this case.

\paragraph{Two visits to the same tail.}
For \(R_7\oplus V\), first sort \(R_7\) by Table~\ref{tab:roots}.
Complete the sort with the following flip lengths in the original stack.
\[
 9,11,13,12,14,5,2,13,\quad 15,17,19,18,17,16.
\]
These flips finish the sort in two visits of eight and six steps.
The only temporary contacts touching the tail are \(\{+1,+14\}\) in
the first visit and \(\{+1,+17\}\) in the second. Thus \(h_V=2\) and
deletion saves \(8+6=14\) flips. The lengths expand \code{OTHER_V}
in \code{verify/diagnostics.py} with \(|X|=7\).

\section{Exact distances for the two families}\label{sec:exact}

Fix one of the twelve roots \(R_m\). For a sorting path of \(\F\)
of length \(L\), consider the three alternatives
\begin{align}
 &2N+2+2q+3a\le 2L,\label{eq:heavy}\\
 &q>0\quad\text{and a sorting path for }F_{m,q-1,a}
       \text{ has length }\ell\text{ with }\ell+13\le L,\label{eq:delC}\\
 &a=1\quad\text{and a sorting path for }F_{m,q,0}
       \text{ has length }\ell\text{ with }\ell+14\le L.\label{eq:delV}
\end{align}

\begin{proposition}[Global path alternatives]\label{prop:bridge}
For every such root, all \(q\ge0\), \(a\in\{0,1\}\) and every real
sorting path, at least one of~\eqref{eq:heavy}--\eqref{eq:delV} holds.
\end{proposition}
\begin{proof}
If some copy of \(C\) has charge at most one, delete it by
Corollary~\ref{cor:savings}. Removing its entire value interval and
standardizing gives precisely \(F_{m,q-1,a}\). Indeed, writing the
input as \(X\oplus C\oplus Y\), each letter of \(Y\) loses \(12\)
from its offset, leaving \(X\oplus Y\), even when \(Y\) is empty.
This gives~\eqref{eq:delC}.
If \(V\) is present with charge at most two, the same corollary
gives~\eqref{eq:delV}. Otherwise the root contributes at least two
by Lemma~\ref{lem:tests}, every \(C\) at least two and the optional
\(V\) at least three. Summing in~\eqref{eq:balance}
gives~\eqref{eq:heavy}. This last case covers a root on its own.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:exact}]
For a pure power, the charges of the \(q\) copies sum to
\(2L-24q\). If each charge is at least two, then \(L\ge13q\).
Otherwise any copy of charge at most one is a nonfirst copy by
Lemma~\ref{lem:tests}. Corollary~\ref{cor:savings} gives a path for
\(C^{\oplus(q-1)}\) of length \(\ell\le L-13\), so induction yields
\(L\ge13(q-1)+13\). The base case \(q=0\) is the empty word,
for which \(L=0\).

For \(\F\) use induction on \(q\), proving \(a=0\) before \(a=1\) for
each \(q\). In~\eqref{eq:heavy}, integrality gives
\[
 L-N\ \ge\ 1+q+\left\lceil 3a/2\right\rceil
          \ =\ 1+q+2a.
\]
In~\eqref{eq:delC} the induction hypothesis for \(q-1\) gives
\(L\ge\ell+13\ge m+1+13(q-1)+14a+13\).
In~\eqref{eq:delV} the result for \(a=0\) at this same \(q\)
gives \(L\ge\ell+14\ge m+1+13q+14\).
When \(q=a=0\), only~\eqref{eq:heavy} can hold. The lower bounds
therefore apply to every sorting path, and Lemma~\ref{lem:upper}
gives equality.
\end{proof}

\begin{corollary}[All large sizes]\label{cor:large}
If \(n\ge19\), a permutation of length \(n\) has distance
\(n+\lfloor(n+17)/12\rfloor\).
\end{corollary}
\begin{proof}
Replacing the last \(C\) in \(F_{m,q+1,0}\) by \(V\) increases the
distance by one at fixed size, by~\eqref{eq:exact}.
Write \(n-19=12q+r\), \(0\le r<12\), and choose \(m=7+r\), \(a=1\).
Then \(m\) runs through \(7,\ldots,18\), and \(m+12q+12=n\).
By~\eqref{eq:exact} the distance is \(n+q+3\).
Since \(n+17=12(q+3)+r\), this is exactly the claimed value.
\end{proof}

For example, \(31=7+12+12\), so \(R_7\oplus C\oplus V\)
has distance \(8+13+14=35\). At \(30\) the same rule gives
\(R_{18}\oplus V\) of distance \(33\). A different word gives one
more flip at that size.

\section{Finite cases and the pancake number}\label{sec:finite}

\subsection{Small witnesses}\label{sec:small}

For a permutation \(w\) of size \(n\), put \(w_{n+1}=n+1\) and define
\[
 B(w)=\sum_{i=1}^{n}\ind{|w_i-w_{i+1}|\ne1}.
\]
Here \(B(w)\) counts breaks, independently of any block boundaries.
Reading backwards from the plate shows that \(B(w)=0\) exactly
at \(\id_n\). Reversal preserves unordered internal neighbours.
Only the pair at the cut can change, so one flip lowers \(B\) by at
most one and \(d(w)\ge B(w)\).

\begin{lemma}[Bounded search]\label{lem:search}
The following recursion returns true exactly when \(d(w)\le l\).
Return true for \(w=\id_n\). Otherwise return false if \(l=0\) or
\(B(w)>l\). In the remaining case take the disjunction of the answers
for \((r_k w,l-1)\) over \(2\le k\le n\), where \(r_k w\) denotes
the word after a flip of length \(k\).
\end{lemma}
\begin{proof}
Induct on \(l\). A nonidentity word requires at least one flip and
at least as many flips as it has breaks. Every nonempty solution
begins with one of the flips in the disjunction. Conversely, if a
recursive call succeeds, prepending the corresponding flip to a
solution of the smaller subproblem gives a solution within the bound.
\end{proof}

The diameters through size \(19\) are known~\cite{Cib}. We give
self-contained checks for the witnesses needed here.
For the eight words \(U_n\) in Table~\ref{tab:small}, \(11\le n\le18\),
the recursion returns false at \(l=n+1\). Each listed path has length
\(n+2\) and ends at \(\id_n\). Thus
\begin{equation}\label{eq:small}
 d(U_n)=n+2=n+\lfloor(n+17)/12\rfloor\qquad (11\le n\le18).
\end{equation}

\subsection{One extra flip at size 30}\label{sec:thirty}

Set \(D=(1,11,3,6,9,4,7,10,5,8,2)\) and \(Z=R_7\oplus D\oplus V\).
The block \(D\) is the size-\(11\) witness listed by Rokicki~\cite{Rok}.
The resulting word and the lengths of its sorting flips are
\begin{equation}\label{eq:special}
\begin{aligned}
 Z={}&(1,5,7,3,6,4,2,8,18,10,13,16,11,14,17,12,15,9,\\[-2pt]
      &\phantom{(}19,23,25,21,24,22,20,26,28,30,27,29),\\
 \text{lengths}={}&(6,2,3,4,7,3,10,12,16,3,20,22,23,28,30,29,28,\\[-2pt]
      &\phantom{(}27,4,2,24,13,11,18,4,6,21,26,24,3,16,12,5,4).
\end{aligned}
\end{equation}

\newpage
\begin{proposition}\label{prop:30}
The distance of \(Z\) is \(34\).
\end{proposition}
\begin{proof}
The sequence in~\eqref{eq:special} gives the upper bound. For the
lower bound we use Lemma~\ref{lem:search} with two optimizations.

\emph{Slack.}
Write \(e=l-B(w)\). At a node with \(e\ge0\), the slack consumed by
a flip of length \(k\) is
\begin{equation}\label{eq:slack}
 \delta_k=1+B(r_k w)-B(w)
 =\ind{|w_k-w_{k+1}|=1}+\ind{|w_1-w_{k+1}|\ne1}.
\end{equation}
This follows by removing the old boundary pair and inserting the new
one. Hence \(\delta_k\in\{0,1,2\}\). Discard exactly the lengths with
\(\delta_k>e\), since their children fail the break bound. For zero
cost the letter \(w_{k+1}\) must be \(w_1-1\) or \(w_1+1\), and the
removed pair must be a break. Looking up the positions of these
values, including the plate and ignoring the value \(0\), lists all
zero-cost moves after restricting to \(2\le k\le n\).

\emph{Inversion.}
View a word as the map from positions to values. Flips act on the right
by involutions of the positions. See also Rokicki~\cite{RokSearch} on inverse stacks. If \(w\) is a product of \(j\) such
involutions, then \(w^{-1}\) is the reverse product. Since the minimum
product length is the sorting distance, \(d(w)=d(w^{-1})\).
Also \(B(w)=B(w^{-1})\). An unordered pair of consecutive positions
occupied by consecutive values corresponds bijectively to a pair of
consecutive values whose positions are consecutive. The plate
condition \(w_n=n\) is invariant under inversion.

At a node, maintain \(w\) and \(w^{-1}\), fixing \(n+1\) in each.
If \(B=0\), accept. Otherwise choose the one with fewer zero-cost
moves, retaining the current first array on a tie. Try every zero-cost
move of this choice. If \(e>0\), also scan \(k=2,\ldots,n\) for all
moves with \(0<\delta_k\le e\). For each child update the pair of
mutually inverse arrays, use \(B'=B+\delta_k-1\),
\(e'=e-\delta_k\), and restore both arrays on return. The choice of
side preserves the decision problem at that node, and \(B'+e'=l-1\).
The induction in Lemma~\ref{lem:search} therefore permits a change
of side at any depth.

For \(Z\), the initial values are \(B=30\), \(l=33\), \(e=3\).
The search in \code{verify/direct.cpp} returned false after
\(1\,143\,107\,626\) recursive calls, including the root, with no limit
on the number of calls. This excludes every shorter sorting path.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Use~\eqref{eq:small} for \(11\le n\le18\),
Proposition~\ref{prop:30} for \(n=30\), and
Corollary~\ref{cor:large} for all other \(n\ge19\). Each witness
gives a lower bound for the maximum. For the asymptotic bound, set
\(b_n=n+\lfloor(n+17)/12\rfloor\). For \(n\ge19\) we have
\[
 12P(n)\ \ge\ 12b_n
 =13n+17-\bigl((n+17)\bmod 12\bigr)\ \ge\ 13n .
\]
Divide by \(12n\) and take the lower limit.
\end{proof}

\clearpage
\section{Formal verification in Lean}\label{sec:lean}

The separate Lean project proves Theorems~\ref{th:main} and~\ref{th:exact}
in Lean 4.19.0 with Mathlib v4.19.0. All names below lie in the
namespace \code{Pancake}. The declaration \code{pancake_number}
combines the permutation property of the witness, its exact distance,
the bound on the pancake number and the real lower limit.
Table~\ref{tab:map} identifies the main declarations.

\subsection{The model and the family argument}

A term of type \code{RealWalk x y L} describes \(L\) legal prefix
reversals taking \(x\) to \(y\). The auxiliary \code{Walk} also admits
lengths zero and one, which \code{Walk.toReal} discards. For each
permutation, \code{sortable} supplies a path of length at most \(2n\).
Thus the infimum of path lengths defining \code{distance} is attained.
The definition \code{diameter} takes the maximum of these distances
over the permutations of \(\id_n\). By relabelling, \code{diameter_iff}
shows that an integer bounds this maximum precisely when
every pair of permutations can be joined in at most that many flips.
The bound \(P(n)\le2n\) also supplies the boundedness needed for the real lower limit.

In Theorem~\ref{th:exact}, \code{Exact x y b} gives a legal walk of
length at most \(b\) and a lower bound of \(b\) on every legal walk.
Together these say that the minimum is \(b\). The root index
\(i\in\{0,\ldots,11\}\) represents \(m=7+i\), and the Boolean tail
parameter is true exactly when \(a=1\).

\begin{table}[htbp]
\centering\small
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}p{.37\linewidth}Y@{}}
\toprule
Part of the proof & Selected declarations\\
\midrule
Sorting paths, Lemma~\ref{lem:upper}
 & \code{Families.Cpower_sort}, \code{Families.family_sort}\\
Path and charges, Lemma~\ref{lem:balance}
 & \code{Physical.record_of_walk}, \code{Physical.balance_of_walk}\\
Projection, Lemma~\ref{lem:projection}
 & \code{Physical.represented}, \code{Physical.Record.price_total},
 \code{Physical.Row.encoding}\\
Local tests, Lemma~\ref{lem:tests}
 & \code{Local.verify_sound}, \code{Local.safe_goal}, the sixteen
 instances in \code{Checks}\\
Deletion, Corollary~\ref{cor:savings}
 & \code{Physical.Interval.coherent}, \code{Physical.Piece.save}\\
All block positions and sizes
 & \code{Physical.layouts}, \code{Physical.pure_layouts}\\
Global path alternatives
 & \code{allFamilyBridges}, \code{pureBridge}\\
Exact distances, Theorem~\ref{th:exact}
 & \code{family_exact}, \code{Cpower_exact}\\
Finite cases, Section~\ref{sec:finite}
 & \code{lower_of_search_false}, \code{small_bounds},
 \code{Exclusion.case_check}, \code{special30_exact}\\
Theorem~\ref{th:main}
 & \code{witness_distance}, \code{main_bound}, \code{liminf_lower},
 \code{pancake_number}\\
\bottomrule
\end{tabularx}
\caption{From a legal walk to the two theorems. The audit prints the
types and axiom dependencies of the principal declarations.}\label{tab:map}
\end{table}

For arbitrary copy counts and final signs, the layout lemmas specify
port ownership, the initial and target patterns and the standardized
word after each permitted deletion. All projections use the same
signed lift of the walk. Together these results give
\code{AllFamilyBridges} and \code{Families.CBridge}, so the only
arguments of \code{family_exact} and \code{Cpower_exact} are the
family indices. The uniform floor bound suffices for
\code{liminf_lower}, independently of the correction at \(30\).

For Lemma~\ref{lem:projection}, \code{Physical.Record.price_total}
sums over contact occurrences. Each temporary contact pays its
weight either on insertion or on removal, according to \(G\).
For \(V\), the proof uses the fact that a zero final bit rules out
exposure throughout the path (\code{Physical.Encoding.tail_quiet}).
For Lemma~\ref{lem:search}, \code{boundedSort_complete} shows that
the search returns true whenever a solution lies within the depth bound.

\clearpage
\subsection{A separate formal proof at size 30}

The formal proof of Proposition~\ref{prop:30} uses the charges to
reduce the search. Suppose that a path sorting \(Z=R_7\oplus D\oplus V\)
has length \(L\le33\). Although \(Z\) is outside the families of
Theorem~\ref{th:exact}, the proofs of Lemmas~\ref{lem:balance} and~\ref{lem:projection}
apply to its blocks as well.
The block \(D\) starts with \(1\) and
\(D\,12\) has no consecutive neighbours.
Thus every initial contact is cut, including those at the joins.
The extended intervals are \([1,8]\), \([8,19]\) and \([19,31]\).
The root and tail use exactly the same local tests as in
Lemma~\ref{lem:tests}, with the same patterns and ownership rules.
The middle row starts at \(0\,D\,12\,0\) with target pattern
\(0\,\id_{12}\,0\). The balance and projection arguments give
\[
 h_{R_7}+h_D+h_V=2(L-30)\le6 .
\]
The root test gives \(h_{R_7}\ge2\). For \(D\), the middle-row test
at budget zero reaches 120 states and no target, so \(h_D\ge1\).
If \(h_V\le2\), the proof of Corollary~\ref{cor:savings} applies
unchanged to the tail. Erasing \(19,\ldots,30\) would save fourteen
or more flips and sort \(R_7\oplus D\) in at most nineteen flips,
which the recursion of Lemma~\ref{lem:search} excludes
(\code{Exclusion.rd_lower}). Consequently \(h_V\ge3\), forcing
\(L=33\) and the charge vector \((2,1,3)\).

The search uses these charges as budgets. Each local state consists
of a signed word and its price, with no history bit for \(V\).
The predicate \code{Local.Config.goal} accepts all target signs.
For each block, a forward search from the start builds a graph.
A backward search marks every target and every state from which a
target is reachable in this graph. Let \(J\) be the set of unmarked
states. The checker verifies that \(J\) contains no target and is
closed under all moves within budget. These two properties imply
by induction on path length that no state in \(J\) can reach a target.

The global search starts at \(Z\) with the plate attached. It tests
the unsigned target at each node and scans all legal prefix lengths
to depth \(33\). It prunes a branch if a price exceeds its budget or
a projection belongs to a certified set \(J\). A solution survives
both tests at every prefix because prices are nonnegative, omitted
local steps preserve the state at zero cost, and all three projections
end at targets. This is \code{Exclusion.search_complete}.
By \code{Exclusion.cached_eq} the price table agrees pointwise with
the defining formula. The evaluation in \code{Exclusion.case_check}
checks all three sets and excludes a solution. With~\eqref{eq:special}
this gives \code{special30_exact}, independently of the C++ search
in Section~\ref{sec:thirty}.

\subsection{Reproducing the verification}

In the project root (code omitted from Hexagon), run
\begin{quote}\small
\begin{verbatim}
lake exe cache get
lake build Pancake
lake env lean Audit.lean
\end{verbatim}
\end{quote}
The audit prints the theorem types and checks the axiom dependencies
of the main results against an explicit list. The finite checks use
\code{native_decide}, so the list includes propositional extensionality,
classical choice, quotient soundness and \code{Lean.ofReduceBool}.
The trusted computation includes the Lean compiler and runtime.

\mbox{\code{python3 verify/paper.py}} compares the 23 words
and flip sequences in~\eqref{eq:CV}, \eqref{eq:macros}, \eqref{eq:special}
and Appendix~\ref{sec:data} with the Lean data.
\mbox{\code{python3 verify/check.py --full}} computes local
prices from~\eqref{eq:price} and from differences of~\eqref{eq:potential}.
It also runs the finite searches, including the C++17 search for \(Z\).
\mbox{\code{python3 verify/exception.py}} repeats the pruned
search for \(Z\). All three scripts run
independently of the Lean proof.

\paragraph{AI disclosure.}
I first conjectured the lower bound with coefficient \(13/12\)
on the basis of a brute-force search in C++. I then used
GPT-6.2 Astra, ChatGPT and Codex to help with the mathematical
analysis, the Lean formalization, the independent checks and the
preparation of this paper. I checked the proof by hand and take full
responsibility for the results.

\clearpage
\appendix
\section{Explicit permutations and flip sequences}\label{sec:data}

Each row gives a permutation followed by the lengths of its flips
in order of execution. A space separates consecutive integers.
The rows are transcribed from the lists in \code{Pancake/FamilyData.lean}.
The two symbolic lists are in~\eqref{eq:macros}, and the size-\(30\)
exception is in~\eqref{eq:special}.

\begin{table}[H]
\centering
\begingroup\fontsize{8.8}{11.0}\selectfont
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.10}
\begin{tabular}{@{}rll@{}}
\toprule
$m$ & $R_m$ & Prefix lengths\\
\midrule
\entry{7}{1 5 7 3 6 4 2}{2 4 6 5 7 5 2 6}
\entry{8}{1 3 7 2 6 4 8 5}{2 5 2 3 6 7 8 5 2}
\entry{9}{1 3 5 9 2 7 4 8 6}{3 6 7 2 8 3 4 9 6 2}
\entry{10}{1 3 5 2 6 10 8 4 9 7}{3 4 2 10 3 7 6 3 2 4 10}
\entry{11}{1 3 5 2 4 7 11 9 6 10 8}{3 6 10 3 2 4 11 8 6 4 3 2}
\entry{12}{1 3 5 2 4 6 8 12 10 7 11 9}{3 5 4 3 2 10 3 12 10 2 9 11 10}
\entry{13}{1 3 5 2 4 6 8 10 13 9 12 7 11}{3 5 4 3 2 6 11 2 3 13 11 2 10 7}
\entry{14}{1 3 5 2 4 6 8 10 7 14 12 9 13 11}{3 5 4 3 2 9 3 11 13 12 14 5 6 4 13}
\entry{15}{1 3 5 2 4 6 8 10 7 9 11 13 15 12 14}{3 5 4 3 2 11 3 5 4 3 2 13 15 14 13 12}
\entry{16}{1 3 5 2 4 6 8 10 7 9 11 13 15 12 16 14}{3 5 4 3 2 11 3 5 4 3 2 13 15 16 2 15 12}
\entry{17}{1 3 5 2 4 6 8 10 7 9 11 13 15 12 17 14 16}{3 5 4 3 2 11 3 5 4 3 2 13 16 15 14 17 16 12}
\entry{18}{1 3 5 2 4 6 8 10 7 9 11 13 15 12 16 18 14 17}{3 5 4 3 2 11 3 5 4 3 2 13 16 18 17 16 2 15 12}
\bottomrule
\end{tabular}
\endgroup
\caption{Root blocks and their sorting sequences of length \(m+1\).}\label{tab:roots}
\end{table}

\begin{table}[H]
\centering
\begingroup\fontsize{8.8}{11.0}\selectfont
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.10}
\begin{tabular}{@{}rll@{}}
\toprule
$n$ & $U_n$ & Prefix lengths\\
\midrule
\entry{11}{1 3 11 5 8 6 2 9 7 10 4}{2 3 11 8 2 4 9 8 4 5 3 6 10}
\entry{12}{1 5 7 3 6 4 2 8 10 12 9 11}{2 4 5 8 4 2 6 3 10 12 11 10 9 6}
\entry{13}{1 5 7 3 6 4 2 8 10 12 9 13 11}{2 4 5 8 4 2 6 3 10 12 13 2 12 9 6}
\entry{14}{1 5 7 3 6 4 2 8 10 12 9 14 11 13}{2 4 5 8 4 2 6 3 10 13 12 11 14 13 9 6}
\entry{15}{1 5 7 3 6 4 2 8 10 12 9 13 15 11 14}{2 4 5 8 4 2 6 3 10 13 15 14 13 2 12 9 6}
\entry{16}{1 5 7 3 6 4 2 8 10 12 9 11 14 16 13 15}{2 4 5 8 4 2 6 3 10 14 16 15 14 13 11 10 9 6}
\entry{17}{1 5 7 3 6 4 2 8 10 12 9 11 13 15 17 14 16}{2 4 6 5 7 5 2 6 13 3 5 4 3 2 15 17 16 15 14}
\entry{18}{1 5 7 3 6 4 2 8 10 12 9 11 13 15 17 14 18 16}{2 4 6 5 7 5 2 6 13 3 5 4 3 2 15 17 18 2 17 14}
\bottomrule
\end{tabular}
\endgroup
\caption{Witnesses with distance \(n+2\) for \(11\le n\le18\).}\label{tab:small}
\end{table}

\end{document}